\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}

\usepackage[margin=1.1in]{geometry}
\usepackage{setspace}
\usepackage{enumitem}
\setlist{itemsep=2pt, topsep=4pt}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}

\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{array}
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\usepackage{xcolor}
\usepackage{listings}
\usepackage{graphicx}
\usepackage{caption}
\usepackage{float}
\usepackage{wrapfig}

\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\definecolor{todocolor}{RGB}{176,58,46}
\definecolor{notecolor}{RGB}{90,90,90}

\newcommand{\Prf}{\mathrm{Prf}}
\newcommand{\Cr}{\mathrm{Cr}}
\newcommand{\Spec}{\mathrm{Spec}}
\newcommand{\monus}{\mathbin{\dot{-}}}
\newcommand{\accept}{\mathsf{accept}}
\newcommand{\reject}{\mathsf{reject}}
\newcommand{\Lean}{Lean}

\newcommand{\RFM}{\textit{RFM}}
\newcommand{\PI}{\textit{PI}}
\newcommand{\RPP}{\textit{RPP}}
\newcommand{\LFM}{\textit{LFM}}

\lstdefinestyle{lean}{
  basicstyle=\ttfamily\small,
  keywordstyle=\bfseries,
  commentstyle=\itshape\color{notecolor},
  morekeywords={example,theorem,def,by,import,axiom},
  morecomment=[l]{--},
  columns=fullflexible,
  keepspaces=true,
  frame=single,
  framerule=0.3pt,
  xleftmargin=1.5em,
  xrightmargin=1.5em,
  aboveskip=10pt,
  belowskip=10pt
}

\title{Where Did Surveyability Go?\\[6pt]
\large Wittgenstein, \Lean{}, and the Machine-Checked Proof}
\author{John Hessler\\[2pt]\small Relic\{Code\} Lab\\\small \href{mailto:jhessle1@jhu.edu}{jhessle1@jhu.edu}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
\noindent
Ludwig Wittgenstein (1889--1951) held that a proof must be surveyable, that following a rule is a
practice rather than a mechanism, and that recasting arithmetic in the
notation of \textit{Principia Mathematica} does not ground it. Interactive
proof assistants such as \Lean{} appear to put pressure on all three claims.
Machine-checked proofs are generated and certified without anyone reading
them; AI systems now find proofs that a small trusted kernel accepts though no
person has followed them; and formal libraries seem to supply the foundation
that Wittgenstein said informal mathematics neither has nor needs. I argue
that each challenge, examined closely, relocates rather than removes
Wittgenstein's concern. What must be surveyable is now the formal statement,
its definitions and the kernel. The kernel's verdict counts as proof because
a community uses it as a criterion, not because a machine follows rules; this
is shown by how the community treats soundness bugs, and it tells against the
recent claim that machine-checked knowledge is a posteriori. And whether a
formal theorem is the theorem mathematicians meant is settled by a decision
about translation, as Wittgenstein said of \textit{Principia}. Finally, I
distinguish two roles a proof can play, as a \emph{certificate} that licenses
use of a result and as a \emph{paradigm} that shapes how its concepts are
applied, and argue that machine checking delivers the first at scale while
leaving the second to human practice.
\end{abstract}


\vspace{1.5em}
\begin{flushright}
\begin{minipage}{0.62\textwidth}
\raggedleft
\textit{The world is the totality of facts, not of things.}\\[4pt]
\small --- Wittgenstein, \textit{Tractatus Logico-Philosophicus}, 1.1
\end{minipage}
\end{flushright}

\bigskip
\section{Introduction}
\label{sec:intro}

Something has changed in how mathematical proofs are checked. Mathematicians
now formalize research-level results in interactive proof assistants such as
\Lean{}, building on a large, community-maintained library, Mathlib. AI
systems search for formal proofs, and results on open problems are announced
on the strength of a single fact: a small program called the kernel has
accepted the proof. To many observers this looks like the fulfilment of a
programme that Wittgenstein spent much of his later life criticizing. On that
programme, mathematics is derivation in a formal system, and a proof is
something a machine can check.

Wittgenstein's philosophy of mathematics is the least studied part of his
work, although more than half of what he wrote between 1929 and 1944 concerns
mathematics, and he once said that his chief contribution had been in that
field.\footnote{See the \textit{Stanford Encyclopedia of Philosophy} entry
``Wittgenstein's Philosophy of Mathematics,'' which quotes his 1944 remark
from \citet[p.~466]{Monk1990}.} Three of its recurring themes bear directly on
proof assistants. The first is \emph{surveyability}: a proof, Wittgenstein
insisted, must be something we can take in, reproduce and recognize again.
Machine-checked proofs are generated by software and checked by software, and
nobody needs to read them. The second is \emph{rule-following}: following a
rule is a practice, sustained by agreement among those who follow it, and not
something a mechanism does on its own. A proof assistant appears to be
precisely a mechanism that checks whether rules have been followed. The third
is his critique of the foundational ambitions of \textit{Principia
Mathematica}: recasting arithmetic as derivation in Russell's logic, he
argued, does not ground arithmetic, because ordinary calculation remains the
standard against which the derivations are judged. Formal libraries such as
Mathlib appear to carry out, at scale, the very project he thought confused.

Two readings of this situation are tempting, and both are mistaken. On the
first, proof assistants \emph{refute} Wittgenstein. The formal project he
doubted is succeeding, so his doubts were misplaced. On the second, proof
assistants \emph{vindicate} him, because \Lean{} manipulates finite strings of
symbols and so seems to embody the finitism often attributed to his middle
period. The second reading fails quickly, since the mathematics formalized in
\Lean{} is thoroughly classical and freely uses completed infinities and the
axiom of choice (\S\ref{sec:finitism}). The first reading takes longer to
answer, and answering it is the main work of this paper.

My thesis is that proof assistants neither refute nor vindicate Wittgenstein.
They \emph{relocate} the questions he asked about proof, and in doing so they
make those questions concrete enough to study. I argue for three
relocations. First, the demand for surveyability does not disappear when
proofs become too large to read. It moves to the formal statement, the
definitions it depends on, the small kernel that checks the proof, and the
human-readable plans that organize large formalizations (\S\ref{sec:survey}).
Second, the kernel's verdict counts as a proof not because a machine has
followed a rule, but because a community uses the verdict as its criterion
for whether the rules were followed. This is visible in how that community
handles soundness bugs, and it tells against the recent claim that
machine-checked mathematical knowledge has become a posteriori
(\S\S\ref{sec:experiment} and \ref{sec:rules}). Third, whether a formal
theorem is the theorem mathematicians meant is not something any checker can
settle. It is decided by people comparing statements, which is what
Wittgenstein said about \textit{Principia} (\S\ref{sec:gap}).

The paper's main positive proposal concerns AI-generated proofs. I
distinguish two roles a proof plays in mathematical practice. As a
\emph{certificate}, a proof licenses the use of a result. As a
\emph{paradigm}, it supplies a pattern that shapes how the concepts involved
are applied. In ordinary practice the two roles come together, because
whoever produces or checks a proof also takes in its pattern. Machine
checking pulls them apart. It delivers certificates at a scale no community
of referees could match, but it leaves the paradigm role to human practice
(\S\ref{sec:ai}).

\paragraph{Relation to recent work.}
The debate over computer-assisted proof is not new. \citet{Tymoczko1979}
argued that the computer-assisted proof of the four-colour theorem introduced
an empirical element into mathematics. \citet{DetlefsenLuker1980} and
\citet{Teller1980} replied that much traditional proof is in the same
position. Two recent preprints bring this debate to proof assistants and AI,
and this paper agrees with each on the diagnosis while departing from each on
the conclusion. \citet{Collin2026} argues that once proof checkers are relied
on, mathematical truth rests on the reliability of physical instruments, so
that machine-checked knowledge becomes a posteriori. He draws on Wittgenstein
on surveyability and rule-following, and he observes that surveyability has
become a design goal. I accept much of his description but reject his
conclusion (\S\ref{sec:experiment}). \citet{Enayat2026} argues that AI proofs
may outpace human understanding, drawing on Wittgenstein's surveyability
requirement and on \citet{Rav1999}, and he separates proof as certification
from proof as a source of understanding. He does not discuss rule-following,
the kernel or the translation into formal language. My
certificate--paradigm distinction is close to his, but I frame it
grammatically rather than epistemically, and the difference has consequences
(\S\ref{sec:ai}). \citet{LandsmanSingh2023} use computer verification to
reconcile Hilbert's and Wittgenstein's opposed criteria of surveyability;
their concern is a general picture of mathematics as a game rather than what
verification delivers.

\paragraph{Plan.}
Section~\ref{sec:witt} sets out the four Wittgensteinian claims the argument
uses. Section~\ref{sec:lean} explains how a proof assistant establishes a
theorem and disposes of the finitist reading. Section~\ref{sec:survey} argues
that surveyability is relocated rather than abolished, and replies to the
claim that a kernel check is an experiment. Section~\ref{sec:rules} examines
the kernel as a criterion of rule-following and develops the
certificate--paradigm distinction for AI-generated proofs.
Section~\ref{sec:gap} turns to the gap between informal and formal
statements. Section~\ref{sec:objections} answers objections, and
Section~\ref{sec:conclusion} concludes.

\section{Wittgenstein on proof}
\label{sec:witt}

\subsection{Periods and labels}

It is customary to divide Wittgenstein's philosophy of mathematics into
phases. After the brief treatment in the \textit{Tractatus}, the middle
period (\textit{Philosophical Remarks} and \textit{Philosophical Grammar},
roughly 1929--1933) develops a finitist, constructivist position: talk of the
infinite is talk about the properties of a rule, not about a completed
totality. The later remarks, collected in \textit{Remarks on the Foundations
of Mathematics} (\RFM) and paralleled in the 1939 Cambridge lectures (\LFM)
and in \textit{Philosophical Investigations} (\PI), shift attention from the
nature of mathematical objects to the role of proof in our practice.

How to label these views is disputed. \citet{Marion1998} defends a finitist
reading, \citet{Wright1980} reads Wittgenstein as an anti-realist, and others
emphasize conventionalist strands. The argument of this paper needs none of
these labels. It relies on four claims, all from the later work, that are
independent of the finitism question.

\subsection{Four claims}
\label{sec:fourclaims}

Throughout, I render Wittgenstein's \textit{\"ubersichtlich} as
``surveyable.''\footnote{Anscombe's translation of \RFM{} uses
``perspicuous.'' I follow \citet{Muhlholzer2006}, \citet{Floyd2023} and
\citet{Buttner2017} in using ``surveyable,'' because the argument concerns the
activity of surveying a proof.}

\paragraph{(a) A proof must be surveyable.}
Part III of \RFM{} opens with the claim that ``a mathematical proof must be
surveyable'' (\RFM{} III \S1). The requirement is not that proofs be short. It
is that a proof be something we can reproduce with certainty and recognize as
the same proof again, in the way we can copy and recognize a picture
\citep{Muhlholzer2006}. \citet{Buttner2017} reads the requirement as a
precondition for applying the word ``proof'' at all, and argues that it does
not commit Wittgenstein to any questionable finitist doctrine.
\citet{Floyd2023} traces the notion through Hilbert's metamathematics and
Turing's analysis of computation, and argues that Wittgenstein's 1939 remarks
on surveyability in \textit{Principia} were shaped by Turing. Her account
matters here because it shows that surveyability was always partly a matter
of \emph{steps} being recognizable, which is exactly the property a proof
checker's rules are designed to have.

\paragraph{(b) Following a rule is a practice.}
The rule-following remarks of \PI{} \S\S185--242 conclude that ``\,`obeying a
rule' is a practice'' (\PI{} \S202).\footnote{The revised translation by
Hacker and Schulte has ``following a rule.''} No interpretation of a rule
fixes what counts as following it, on pain of the regress set out in \PI{}
\S201; what fixes it is a shared way of acting. Wittgenstein also notes that
mathematicians do not, as a rule, fall into disputes over whether a rule has
been obeyed (\PI{} \S240). This agreement is the background against which
calculation takes place, not a justification of it. \citet{Kripke1982} gave
the most influential reconstruction of these remarks. I do not rely on his
sceptical solution, only on the point that the correctness of rule-following
is a public matter. Two further remarks address machines directly. In \PI{}
\S193 Wittgenstein considers the machine ``as a symbol'' of its own way of
working: we speak as if its future movements were already determined, while
knowing that the actual machine can bend, break or melt. And in \RPP{} I
\S1096 he says of Turing's ``machines'' that they are humans who calculate.

\paragraph{(c) Formalization does not ground arithmetic.}
Wittgenstein describes his aim with respect to Russell's logic as attacking
it ``from without,'' not by finding errors within it but by questioning ``its
position, its office'' (\RFM{} VII \S19).\footnote{The remark is V \S16, p.~174
in the first edition, where \citet{Bernays1959} quotes it.}
\citet{Muhlholzer2006} reconstructs Part III of \RFM{} as two objections to
logicist foundations. First, the proof-patterns of a system like
\textit{Principia}, once they grow large, are not surveyable and so lack
criteria of identity: we cannot tell whether two of them are the same
pattern. Second, making them surveyable requires abbreviations, concepts and
procedures from outside the foundational framework, which shows mathematics
to be a mixture of techniques rather than one system. Both objections, we
will see, transfer directly to proof assistants. \citet{Gandon2012} defends
logicism against M\"uhlh\"olzer's reading.

\paragraph{(d) A proof is a paradigm, not an experiment.}
For the later Wittgenstein, a proof does not discover a fact about an
independent realm. It establishes a new standard for how we apply concepts.
When he says that a proof introduces a new concept, he explains, he means
that it ``puts a new paradigm among the paradigms of the language,'' and he
adds that the proof changes our grammar and our concepts (\RFM{} III \S31).
Closely connected is his repeated contrast between proof and experiment. An
experiment's outcome is a prediction that could have gone otherwise; a
proof's result is adopted as a rule, and departures from it are counted as
mistakes. This contrast will be central in \S\ref{sec:experiment}.

\section{How a proof assistant establishes a theorem}
\label{sec:lean}

\subsection{Terms, types and the kernel}

\Lean's logic is a dependent type theory. In such a system, propositions are
types and proofs are terms of those types, so that checking a proof amounts
to checking that a term has the right type. The kernel decides judgements of
the form
\begin{equation}
  \Gamma \vdash t : \varphi,
  \label{eq:typing}
\end{equation}
read ``in context $\Gamma$, the term $t$ is a proof of the proposition
$\varphi$.'' We can think of the kernel as a procedure
$K(\Gamma, t, \varphi) \in \{\accept, \reject\}$.

The architecture around the kernel is what matters philosophically. Users
rarely write proof terms. They write \emph{tactic} scripts: instructions
that tell the system how to construct a term, often with heavy automation.
The tactic machinery is large, complex and untrusted. Its output, the term
$t$, is passed to a kernel that is small, simple and trusted. If the tactic
machinery misbehaves, the worst case is that the kernel rejects the result.
This separation of a large untrusted proof generator from a small trusted
checker is known as the \emph{de Bruijn criterion}, and it is the main
reason to believe a machine-checked proof \citep{Pollack1998}. \Lean's terms
can also be exported and rechecked by independently written kernels, of
which several now exist \citep{deMouraKernelBugs}.

Two further features will matter below. First, much of what a mathematician
would call the content of a formalization lies in its definitions and
conventions, which in Mathlib are shared across the whole library and
reviewed by its maintainers. Second, large collaborative formalization
projects are commonly organized around a \emph{blueprint}: a
human-readable document that sets out the definitions and lemmas to be
formalized and the dependencies among them, and that is linked to the formal
code.

\subsection{Why finitism is the wrong hook}
\label{sec:finitism}

It might seem that a proof assistant, which manipulates finite symbolic
objects by mechanical rules, must embody the finitism of Wittgenstein's
middle period. It does not. The \Lean{} reference lists four standard axioms:
propositional extensionality (\texttt{propext}), quotient soundness
(\texttt{Quot.sound}), the axiom of choice (\texttt{Classical.choice}), and
\texttt{sorryAx}, which implements the placeholder \texttt{sorry}, can prove
anything, and must not appear in a finished proof \citep{LeanAxioms}. The law
of excluded middle is derived from choice. Mathlib relies on choice
throughout, often where ordinary mathematical practice would not notice it.
Any theorem can be queried for the axioms it depends on:
\begin{lstlisting}[style=lean]
theorem my_result : ... := by ...
#print axioms my_result
-- 'my_result' depends on axioms: [propext, Classical.choice, Quot.sound]
\end{lstlisting}
The mathematics formalized in \Lean{} is therefore classical mathematics,
complete with completed infinite totalities. Whatever proof assistants show
about Wittgenstein, it is not that finitism has been vindicated.

Something of the middle-period view survives, however, and it sets up the
argument of the next section. Every \Lean{} proof, whatever it is about, is a
finite object checked by a terminating procedure. Talk of infinite objects is
cashed out as rules for constructing and using terms. This is close to the
middle-period thought that infinity belongs to a rule rather than to a
totality. The point is not that \Lean{} is finitist. It is that a proof
assistant makes vivid the gap between what a proof is \emph{about} and what a
proof \emph{is}: a finite, checkable object whose status as a proof depends
on how we use it.

One further detail will be useful later. Proofs that use compiled code to
evaluate expressions, instead of the kernel's own reduction, receive an
additional axiom of their own, which records that they depend on the
correctness of the whole compiler and not just the much smaller kernel
\citep{LeanAxioms}. \Lean{} thus marks, inside each theorem, exactly where
trust in machinery beyond the kernel enters.

\subsection{AI in the loop}

Since 2025, language models have been used to search for \Lean{} proofs and,
increasingly, to translate informal statements into \Lean{}. The pipeline is
simple. A problem is stated formally, by a person or by a model; a model
searches for a proof; the kernel checks the resulting term; and, if it is
accepted, the result is announced. At no point does anyone need to read the
proof. This is the situation that most sharply tests Wittgenstein's claims,
and I return to it in \S\ref{sec:ai} and \S\ref{sec:autoformal}.
\section{Surveyability relocated}
\label{sec:survey}

\subsection{The challenge}

Tymoczko's challenge was posed by the computer-assisted proof of the
four-colour theorem in 1976. The proof reduced the theorem to the claim that
each of a very large set of configurations has a certain property, and
established that claim by computer. No mathematician could check the
configurations by hand. \citet{Tymoczko1979} concluded that accepting the
theorem required changing the concept of proof: the proof was no longer a
surveyable a priori argument, but relied on the empirical reliability of a
machine.

Proof assistants sharpen the challenge in three ways. First, the proof that
is actually checked is the term $t$ in \eqref{eq:typing}, and that term is
generated by tactics and not normally displayed. What the user writes is a
recipe for building a proof, not the proof. Second, some of the work of
checking is not recorded in the term at all. When the kernel decides that two
expressions are equal by unfolding definitions, the computation it performs
is carried out during checking and leaves no trace in the proof object
\citep{Collin2026}. Third, the scale is no longer that of one exceptional
theorem. Entire areas of mathematics are being formalized, and AI systems
generate proofs that nobody intends to read. If surveyability is a condition
on something counting as a proof, it seems that most machine-checked proofs
fail it.

\subsection{What is still surveyed}
\label{sec:relocation}

The challenge assumes that the only candidate for survey is the proof term.
But a machine-checked theorem is accepted on the basis of several things, and
several of them are not only surveyable but are deliberately designed to be.
I want to argue that the requirement has moved to them.

\paragraph{The statement and its definitions.}
The kernel certifies that the term $t$ proves the formal proposition
$\varphi$. Whether $\varphi$ says what was meant is a separate question, and
the only way to answer it is for a person to read $\varphi$ and the
definitions it uses and compare them with the intended informal claim. In
formalization practice, this reading is the point at which human scrutiny
concentrates. The statement must be surveyable in exactly Wittgenstein's
sense: someone must be able to take it in, reproduce it, and recognize it as
saying the same as the informal theorem. Section~\ref{sec:gap} shows how much
depends on this.

\paragraph{The kernel.}
The de Bruijn criterion is, in effect, a surveyability requirement in
engineering form. The reason to keep the trusted kernel small is that a small
kernel can be read, audited and understood, and can be reimplemented
independently. Pollack's \citeyearpar{Pollack1998} question of how one is to
believe a machine-checked proof receives the answer that one believes it by
believing a checker small enough to be inspected. The surveyability that the
proof term lacks is supplied, one level up, by the checker that every proof
term must pass.

\paragraph{The blueprint.}
Large formalizations are organized around a human-readable plan that lists
the definitions and lemmas and shows how they depend on one another. A
blueprint is a surveyable proof of the \emph{structure} of the proof. It does
not let anyone check each step, but it lets a reader take in how the result
is assembled from its parts, which is close to what Wittgenstein meant when he
asked that a proof be something we can take in as a whole.

Taken together, these observations show that formal mathematics has not
abandoned surveyability. It has redistributed it. The proof term is no longer
surveyed. The statement, the definitions, the kernel and the blueprint are,
and the practice of formalization is organized to keep them so.
\citet{Collin2026} makes a closely related observation: surveyability, he
says, has become a design goal rather than a given property of proofs. I
agree, and add two points. The first is that the redistribution includes the
blueprint, a surveyable object that has no analogue in the four-colour debate.
The second is more important. Collin takes the shift to show that
mathematical knowledge now rests on empirical warrant. I think it shows the
opposite, and the next subsection explains why.

It is worth noting that the four-colour theorem itself illustrates the
relocation. The theorem that prompted Tymoczko's worry was later given a
complete formal proof in the Coq proof assistant \citep{Gonthier2008}. The
case analysis remains far too large to survey; what became surveyable was the
formal statement of the theorem and the small checker that certified the
whole.

\subsection{Is a kernel check an experiment?}
\label{sec:experiment}

The strongest case that machine checking turns mathematical knowledge
empirical is Collin's. His argument proceeds in steps. A proof checker is a
program running on physical hardware. Whether that hardware behaves as
specified is established by engineering and testing, which are the methods
of the natural sciences. Let $\Prf_T(d,\varphi)$ say that $d$ is a derivation
of $\varphi$ in theory $T$; this is a decidable relation between ideal
objects. What we observe is an event $E$: a kernel $K$, compiled by a
compiler $C$, running under an operating system $S$ on hardware $H$, accepts
$(d,\varphi)$. If $K$, $C$, $S$ and $H$ all behave as specified, then $E$
entails $\Prf_T(d,\varphi)$:
\begin{equation}
  \Spec(K,C,S,H) \;\wedge\; E \;\Longrightarrow\; \Prf_T(d,\varphi).
  \label{eq:conditional}
\end{equation}
But the conjunct $\Spec(K,C,S,H)$ is a hypothesis about the physical world,
supported by design, testing and experience, and it cannot be established
deductively. So the most we can have is a credence,
\begin{equation}
  \Cr\big(\Prf_T(d,\varphi) \mid E\big) \;=\; 1 - \eta,
  \label{eq:credence}
\end{equation}
where $\eta$, the combined probability of a fault in kernel, compiler,
operating system or hardware, is very small but estimated from experience
rather than computed a priori. The warrant for $\varphi$ is then the
testimony of an instrument, and our knowledge of $\varphi$ is a posteriori.

Much of this should be granted. The event $E$ is physical, $\eta$ is greater
than zero, and soundness bugs in proof checkers are real; I discuss a recent
case below. Collin also anticipates the obvious reply, that human checking is
fallible too. He accepts that it is, but argues that a human proof remained,
in principle, something any competent person could re-live, and that this
ideal was regulative for the concept of proof. Once instrument verdicts are
treated as establishing truth, empirical warrant becomes part of what
mathematical truth is.

I do not deny any of Collin's premises. I deny that they support his
conclusion, for three reasons.

\subsubsection*{First reason: two questions}

Two questions need to be kept apart:
\begin{equation}
  \text{(Q1)}\quad \Prf_T(d,\varphi)\,?
  \qquad\qquad
  \text{(Q2)}\quad \text{Did the run } E \text{ compute } \Prf_T \text{ correctly?}
  \label{eq:twoquestions}
\end{equation}
(Q1) is settled by the rules of $T$, and nothing about hardware enters into
it. (Q2) is an empirical question, and it is the one to which Collin's
credence \eqref{eq:credence} belongs. The same distinction applies to a
person adding a column of figures. Whether the sum is $4{,}821$ is fixed by
arithmetic; whether I added correctly just now is an empirical matter about
me, my attention and my eyesight. Nobody concludes from the second that
arithmetic is a posteriori. The quantity $1-\eta$ measures our confidence in
a particular run of a calculation, not the epistemic status of what the
calculation establishes.

This reply has a history. Within a year of Tymoczko's paper,
\citet{DetlefsenLuker1980} answered him with a parity argument: by reasoning
exactly analogous to his, much traditional mathematical proof must be seen as
resting on ``empirical'' evidence, since it relies on calculations whose
correct execution is a contingent matter. The computer-assisted proof of the
four-colour theorem was therefore less novel than Tymoczko claimed.
\citet{Teller1980} replied in the same issue. I accept Detlefsen and Luker's
parity but draw a different moral from it. They used it to argue that the
computer changed nothing. I use it to locate where the empirical element has
always been. It attaches to confidence in particular executions of
calculations, which is (Q2), and it never made mathematics itself empirical.
Collin's $1-\eta$ is the same element, measured for a machine rather than a
person.

\subsubsection*{Second reason: the direction of correction}

If the kernel's verdict were a measurement, a surprising verdict could count
as evidence against our mathematical expectations, as a surprising reading
can overturn a physical theory. That is not how such verdicts are treated.
When a checker accepts something known to be false, or rejects a derivation
known to be correct, the result is classified as a bug in the checker or an
error in the formal statement, and the checker is repaired. The direction of
correction runs from the mathematics to the machine and never the reverse.
This is the normative role Wittgenstein assigned to calculation (claim (d)):
the result is adopted as a criterion, and departures from it count as errors.
The kernel is used the way a ruler is used. When it disagrees with the
standard, it is the ruler that is wrong.

A recent episode shows the pattern clearly. In July 2026 \Lean{} issued two
point releases, 4.32.1 and 4.32.2, each fixing a kernel soundness bug that
allowed a malicious metaprogram to make the kernel accept a proof of
\texttt{False}, and therefore of any proposition
\citep{LeanRelease4321,LeanRelease4322}. The first was found by Patrick Hulin
with the help of an AI model; the second, in the kernel's handling of nested
inductive types with phantom type parameters, was discovered by Ramana Kumar.
Three features of the response matter.

First, nobody treated the accepted proof of \texttt{False} as a discovery
about mathematics. It was a defect, the kernel was patched, and a release was
issued. Second, the community's safeguard was agreement among independent
checkers. The independently written checker \texttt{nanoda} did not share the
second bug, although Kumar showed that a proof could combine it with a
separate \texttt{nanoda} bug, which was then fixed as well
\citep{LeanRelease4322}. Third, and most telling, the \Lean{} developers have
fixed in advance what is to count as the machine going wrong. Their published
guidance states that a candidate counts as a kernel soundness bug only if the
official kernel accepts an exported proof of \texttt{False} under the
standard prelude and permitted axioms, and it describes a ``paranoid'' check
that reruns a development through several independent kernels
\citep{deMouraKernelBugs}.

That guidance is a rule, laid down by a community, for when a run of the
machine counts as a fault. The pattern is not peculiar to \Lean{}. The
developers of Coq maintain a public list of critical bugs, classified by
whether they could be triggered by accident, and one study reports roughly
one critical bug a year \citep{MonniauxBoulme2022}. In each case the fault is
identified by comparison with a standard that is not itself in question.

\subsubsection*{Third reason: the machine as symbol}

Collin draws on \PI{} \S193 to separate the ideal machine, whose movements
seem fixed in advance, from the actual machine, which can fail. He takes the
gap between them to show that reliance on actual machines introduces
empirical warrant. But the point of \S193 runs the other way. Wittgenstein's
observation is that we use the machine \emph{as a symbol} of its way of
working, and that it is by comparing the actual machine with that symbol that
we say it has gone wrong. The ideal is the standard against which faults are
detected, not a hypothesis that observation might refute. That is precisely
how the kernel functions in practice. Its specification is the symbol, its
runs are the actual machine, and a discrepancy between them is a fault in the
run, identified by procedures like those just described.

\subsubsection*{The regulative ideal}

Collin's strongest point is the regulative ideal: a human proof could, in
principle, be re-lived by any competent person, and a machine verdict cannot.
My reply is that the ideal is not given up. It moves, as \S\ref{sec:relocation}
argued. What can be re-lived is now the statement, the definitions, the small
kernel and the blueprint. And the check itself can be repeated: by running
the kernel again, by running an independent kernel, or by having a different
team run it on different hardware. Collin describes such repetition as
replication, the language of experiment. But repeating a calculation to make
sure it was done correctly is ordinary mathematical practice, and it is how
calculation guards against error without thereby becoming an experiment.

Two concessions keep the argument honest. First, Collin is right that the
kernel cannot tell us whether $\varphi$ is the theorem anyone meant, and that
this question is not settled by any calculation; I return to it in
\S\ref{sec:gap}. Second, he may be right about where practice is heading. If
certified results come to vastly outnumber anything a community can survey,
the normative use of the kernel could erode, and the concept of proof could
change with it. My claim concerns current practice and the grammar of
``proof'' as it now stands. In that practice the kernel's verdict functions as
a criterion, and machine-checked theorems are not, in the sense that matters,
known empirically.
\section{Rule-following, the kernel, and AI-generated proofs}
\label{sec:rules}

\subsection{Does the kernel follow rules?}

It is natural to describe a proof checker as a machine that checks whether
rules have been followed. On Wittgenstein's view this description needs care.
A mechanism does not follow a rule in the sense that matters for
rule-following, because nothing in the mechanism itself fixes what counts as
following the rule correctly rather than malfunctioning. That is the lesson
of \PI{} \S193. The machine's ideal behaviour is something we read into it;
its actual behaviour is whatever the physical system does. When the two
diverge, we say the machine has gone wrong, and we can say this only because
the standard of correctness lies outside the machine.

Wittgenstein's remark that Turing's ``machines'' are humans who calculate
(\RPP{} I \S1096) makes a complementary point. Turing's analysis of
computation began from a person carrying out a calculation by rote, and its
idealized machines are abstractions of that human activity. The normativity
of computation is inherited from the practice of calculating, not generated
by the mechanism.

Applied to \Lean{}, this yields a simple but important claim. The kernel does
not follow the rules of type theory; a community uses the kernel as its
criterion for whether those rules have been followed. The kernel's
$\accept$ means ``this term has the type it is claimed to have'' because, and
only because, the practice around the kernel treats it that way.

\subsection{What licenses the kernel's verdict}
\label{sec:kernel}

What, then, licenses the community in treating the kernel's verdict as a
criterion? The answer is a set of features of practice rather than a
property of the machine. The trusted base is small enough to inspect. It has
been reimplemented independently, so that a verdict can be confirmed by
checkers that share no code. The kernel and its specification are open to
review, and its track record is public, including its failures. Each of these
is a way in which agreement in the use of the kernel is secured and
maintained.

\Lean{} even marks, inside the theorems themselves, where reliance on
machinery beyond this base enters. As noted in \S\ref{sec:finitism}, proofs
that use compiled evaluation carry an additional axiom recording their
dependence on the compiler. This is the community recording, theorem by
theorem, where its agreement is placed. It is a striking confirmation of
Wittgenstein's point that the authority of calculation rests on agreement:
here the agreement is made explicit and tracked.

None of this is a sceptical conclusion. The point is not that the kernel's
verdict is unreliable, still less that it is arbitrary. The point is about
what makes the verdict count as a proof. Rule-following scepticism of
Kripke's kind applies to human checkers as much as to machines, and the
machine creates no new sceptical problem. What it changes is where the
agreement that sustains the practice is located.

\subsection{AI-generated proofs: certificate and paradigm}
\label{sec:ai}

Since 2025, AI systems have begun to produce proofs of open problems that are
accepted because \Lean's kernel accepts them. The case of Erd\H{o}s problem
\#124, discussed in \S\ref{sec:cases}, shows that people still have to read
the \emph{statement} of such results. But the proof itself can enter the
literature without having passed through a single human mind. The question
is whether such a thing is a proof in Wittgenstein's sense, and if not, what
it is.

One quick answer says it is obviously a proof, because it is correct.
Another says it obviously is not, because no one understands it. Both answers
miss what is distinctive about Wittgenstein's view. The interesting question
about a proof, for him, is not whether it is correct, nor whether someone is
in a particular mental state with respect to it. It is what the proof
\emph{does} in our practice. On his account a proof does two different jobs,
which ordinary mathematical life keeps together and machine checking pulls
apart.

\paragraph{The certificate role.}
The first job is to \emph{license use}. Once a theorem is proved, it may be
asserted, cited and applied in later proofs. Call this the proof's role as a
\emph{certificate}. A certificate answers the question ``may I use this?''
For this role it does not matter how the proof goes or who has followed it.
What matters is that the community accepts that a proof has been given.

\paragraph{The paradigm role.}
The second job is to \emph{serve as a paradigm}. Wittgenstein repeatedly
insists that a proof does not merely report that a result holds. It exhibits
a pattern that we then adopt as a standard for applying our concepts: it
``puts a new paradigm among the paradigms of the language'' (\RFM{} III \S31).
Euclid's proof that there is no largest prime is an example. It does more
than certify a fact about primes. It teaches a construction that later
mathematicians reuse: given primes $p_1,\dots,p_n$, every prime factor $q$ of
\begin{equation}
  N \;=\; p_1 p_2 \cdots p_n + 1
  \label{eq:euclid}
\end{equation}
satisfies $q \notin \{p_1,\dots,p_n\}$. That construction partly fixes what we
mean by ``infinitely many primes.'' After the proof, the claim that some
finite list contains every prime is not merely false. It is something we know
how to refute, and that know-how is part of the concept. Call this the
proof's role as a \emph{paradigm}.

\paragraph{How machine checking separates them.}
In ordinary practice the two roles come together, because the person who
produces or checks a proof also takes in its pattern. Even very long refereed
proofs are certified by people who, at least in part, follow them. Machine
checking separates the roles cleanly. The kernel certifies, and nobody takes
in the pattern. The theorem joins the library as a usable rule, but no
concept has been reshaped, because nobody has seen how the parts connect. In
Wittgenstein's terms, the AI-generated proof functions as a certificate
without functioning as a paradigm.

\paragraph{Grammatical, not epistemic.}
This distinction is close to one already in the literature, and the
difference matters. \citet{Rav1999} distinguishes proofs, which carry methods
and constructions, from formal derivations, which merely certify.
\citet{Enayat2026} draws on Rav to anticipate many certified but
unilluminating AI proofs. On that framing the deficit of an AI proof is
\emph{epistemic}: we know less than we would if we understood it. The
framing proposed here is \emph{grammatical}. The deficit is not a missing
state of understanding in anyone's head. It is a missing role in the
practice: the proof has not become a standard that we use when we apply the
concepts it concerns.

The grammatical framing has two advantages. First, it avoids appeal to inner
states, and so remains faithful to the rule-following considerations of
\S\ref{sec:fourclaims}. Whether a proof plays a paradigm role is a public
matter: whether its method is reused, taught, cited as the reason something
holds, or used to decide new cases. Second, it makes the distinction
observable. One can look at how AI-certified results are used. If they
function mostly as black-box lemmas, cited for their conclusions and never
for their methods, that is evidence that they are certificates only.

A second kind of evidence is the long-standing practice of re-proving known
theorems. Gauss gave several proofs of quadratic reciprocity, and
mathematicians continue to seek new proofs of results long since settled;
\citet{Dawson2006} catalogues their reasons. On a view on which proofs are
only certificates, this practice is pointless, since the theorem was already
established. On the view proposed here it is natural. A new proof gives an
old result a new paradigm role, connecting it to other concepts in a new
way. The same will apply to AI-certified theorems. Suppose a result is first
proved by a model and certified by the kernel, and a human-readable proof
appears a year later. On the certificate view, the second event adds nothing
to the theorem's status. On the paradigm view, the second event is where the
mathematics, in Wittgenstein's sense, takes place.

\paragraph{Three clarifications.}
First, the distinction concerns use, not origin. Nothing here implies that a
proof found by a machine cannot become a paradigm. If a mathematician
studies an AI-generated proof, extracts its idea and reuses it, the proof has
become a paradigm. Provenance is irrelevant; uptake is what counts. Second,
certificates are not second-class. A large part of mathematics runs on
results that most of their users have never followed, and certification at
scale is a real gain, one that formal verification delivers more reliably
than refereeing. The claim is only that certification is not the whole of
what proof has been. Third, the line is not sharp. A proof can be partly
surveyed, or surveyed at the level of its blueprint but not its details, and
such cases fall between the two roles. That is as it should be: Wittgenstein's
concepts are family-resemblance concepts, and an account of them should not
claim more precision than the practice has.

The upshot connects with \S\ref{sec:kernel}. The kernel can do the
certifying, because certification requires only that the rules were
followed, and the practice around the kernel gives good grounds for taking
its verdicts that way. What the kernel cannot do is make a proof a paradigm,
because that requires the proof to be taken up into how people go on
applying concepts. In the terms of \PI{} \S151, a paradigm is what lets us
say ``Now I can go on!'' That step belongs to the practice, and in particular
to whoever comes to see, in the proof, why the result holds.

\subsection{Adversarial provers}

One more consequence deserves mention. Both of the 2026 \Lean{} kernel bugs
discussed in \S\ref{sec:experiment} could be exploited only by a deliberately
malicious metaprogram. An optimizer searching for proofs is exactly the kind
of agent that might stumble on such a route, not from malice but because it
rewards whatever the checker accepts. The \Lean{} developers accordingly
recommend a separate workflow for checking proofs that may be dishonest
\citep{LeanRelease4321}. AI provers therefore make the community's checking
practice more important, not less. The more proof search is delegated to
systems that do not care what the rules are for, the more the authority of
the verdict depends on the human practice that maintains the checker.

\subsection{Who follows the rule?}

We can now say how rule-following is distributed in AI-assisted formal
mathematics. The model \emph{guesses}: it proposes candidate proofs, with no
commitment to their correctness. The kernel \emph{calculates}: it performs a
check whose correctness conditions are fixed by its specification. The
community \emph{accepts}: it treats the kernel's verdict as a criterion,
maintains the checker, decides what counts as its failure, and reads the
statements whose proofs it certifies. Rule-following is not located in any
one of these. It is distributed across a practice, as Wittgenstein suggested
it always is.
\section{The formalization gap}
\label{sec:gap}

\subsection{Wittgenstein on \textit{Principia}}

Wittgenstein's quarrel with \textit{Principia} was not that its derivations
were invalid. It was about their claim to ground arithmetic. A derivation in
Russell's notation of a large arithmetical identity is not surveyable, and if
we want to know whether it establishes what it claims, we check it against
ordinary calculation, not the other way round. Ordinary arithmetic is
therefore the criterion for whether the formal version is correct, and the
formal system cannot be its foundation \citep{Muhlholzer2006}.

The structure of the point can be made explicit. Let $\sigma$ be an informal
statement, $\tau$ a translation into a formal language, and $t$ a proof term.
Establishing $\sigma$ by formal means involves two steps:
\begin{equation}
  \sigma
  \;\xrightarrow{\ \ \tau\ \ }\;
  \varphi \coloneqq \tau(\sigma)
  \;\xrightarrow{\ \ K\ \ }\;
  K(\Gamma, t, \varphi) = \accept .
  \label{eq:pipeline}
\end{equation}
The kernel settles the second arrow. Wittgenstein's worry sits at the first.
Schematically,
\begin{equation}
  \underbrace{\ \Gamma \vdash t : \tau(\sigma)\ }_{\text{checked by } K}
  \qquad\text{but}\qquad
  \underbrace{\ \tau(\sigma) \text{ says what } \sigma \text{ says}\ }_{\text{checked by no algorithm}}
  \label{eq:gap}
\end{equation}
No amount of checking on the right-hand side of \eqref{eq:pipeline} can close
a gap on the left. Whether the translation is faithful is a judgement made by
people who understand both $\sigma$ and $\varphi$.

\subsection{Conventions as grammar}
\label{sec:conventions}

The gap is not only a matter of occasional error. It is built into formal
mathematics through conventions that make the formal language differ,
deliberately, from informal usage. Mathlib's treatment of partial operations
is the clearest example. Division is total, and subtraction on the natural
numbers is truncated (``monus''):
\begin{align}
  x / 0 &\coloneqq 0 \quad\text{(and } 0^{-1} \coloneqq 0\text{)},
  \label{eq:divzero}\\
  a \monus b &\coloneqq \max(a-b,\,0), \qquad\text{so } 3 \monus 5 = 0.
  \label{eq:monus}
\end{align}
In \Lean:
\begin{lstlisting}[style=lean]
example : (3 : Nat) - 5 = 0 := rfl            -- truncated subtraction
example (x : Real) : x / 0 = 0 := div_zero x  -- total division
\end{lstlisting}
Other partial functions are likewise made total with ``junk values.''

These conventions are defensible, and the best defence is Buzzard's
\citeyearpar{Buzzard2020}. Defining a total division proves nothing false,
because any theorem that needs a nonzero denominator still carries that
hypothesis. When a mathematician writes $a/a = 1$, the condition $a \neq 0$
is implicit in the notation; \Lean{} moves that side condition out of the
notation and into the statement of the theorem:
\begin{equation}
  \underbrace{\ \frac{a}{a} = 1\ }_{\text{informal: } a \neq 0 \text{ implicit}}
  \qquad\leadsto\qquad
  \underbrace{\ \forall a \,\big(a \neq 0 \rightarrow a/a = 1\big)\ }_{\text{\Lean: side condition explicit}}
  \label{eq:sidecondition}
\end{equation}
Buzzard presents this as mathematically equivalent and more convenient in
type theory, not as a better way of doing mathematics. In the discussion of
his post, Mart\'in Escard\'o objected that computers should adapt to
mathematicians rather than the reverse.

From a Wittgensteinian point of view, the interesting feature of this exchange
is that both sides are right about different things. Buzzard is right that the
same mathematics is preserved. Escard\'o is right that something has changed.
What has changed is the grammar: the same mathematical content is expressed
with the rule placed elsewhere. That is exactly the kind of change
Wittgenstein had in mind when he spoke of grammar, and it shows why the
question ``does $\varphi$ say what $\sigma$ says?'' cannot be answered by
inspecting symbols alone. It requires knowing the grammar of both languages.
A recent audit of \Lean{} benchmarks lists exactly these conventions among
the ``encoding hazards'' that can silently change what a statement means, or
make a statement that looks false provable \citep{Faults2026}.

\subsection{Documented mismatches}
\label{sec:cases}

The gap is not hypothetical. Table~\ref{tab:cases} collects documented cases.

\begin{table}[ht]
\centering
\small
\begin{tabularx}{\textwidth}{@{}P{3.1cm}LP{2.8cm}@{}}
\toprule
\textbf{Case} & \textbf{What went wrong} & \textbf{Source} \\
\midrule
Erd\H{o}s problem \#124 (2025) &
Erd\H{o}s posed related questions in different papers; only the harder
version carries a gcd hypothesis. An AI system proved the easier version,
formalized in \Lean{}; the harder version remains open. &
\citet{Erdos124} \\
\addlinespace
Gemini on open Erd\H{o}s problems (2026) &
Fifty of the system's correct solutions were technically valid but
mathematically vacuous: the problem statements had been read in ways that
missed Erd\H{o}s's intent. &
\citet{Feng2026} \\
\addlinespace
miniF2F (488 problems) &
Discrepancies between formal and informal statements in more than half of
the problems; corrected in a revised benchmark. &
\citet{Ospanov2025} \\
\addlinespace
Five \Lean{} benchmarks &
4{,}833 findings, including 398 mechanically certified issues such as
counterexamples, vacuous theorems and unsound axioms. &
\citet{Faults2026} \\
\bottomrule
\end{tabularx}
\caption{Documented mismatches between formal or interpreted statements and
their intended informal content.}
\label{tab:cases}
\end{table}

The Erd\H{o}s case is the most instructive. Erd\H{o}s stated related
questions in more than one place, and the versions differ by one hypothesis.
Writing $H(\vec d)$ for a density condition on a tuple of bases
$\vec d = (d_1,\dots,d_r)$, and $R_k(\vec d)$ for the relevant
representability condition,\footnote{For the exact definitions, see
\citet{Erdos124}. The display abstracts from them; it is meant only to show
where the two statements part.} the two versions have the shape
\begin{align}
  \varphi_{\text{easy}} &: \quad \forall \vec d\;\big(H(\vec d) \rightarrow R_0(\vec d)\big),
  \label{eq:erdos-easy}\\
  \varphi_{\text{hard}} &: \quad \forall \vec d\;\forall k \geq 1\;
     \big(H(\vec d) \wedge \gcd(d_1,\dots,d_r) = 1 \rightarrow R_k(\vec d)\big).
  \label{eq:erdos-hard}
\end{align}
An AI system proved $\varphi_{\text{easy}}$, and the proof was formalized in
\Lean{}. The kernel was right, and the proof was correct. Which theorem had
been proved, and whether it was the problem Erd\H{o}s cared about, was settled
only by people comparing the formal statement with Erd\H{o}s's papers. In the
discussion that followed, Kevin Buzzard pointed out that the easier version
appeared only in two little-known problem collections from 1997, and that
Erd\H{o}s may simply have stated it carelessly there.

The Gemini study shows that the problem does not depend on formalization
\citep{Feng2026}. Its solutions were verified in natural language and by human
experts, not by a proof assistant. The difficulty arose anyway, because the
step at issue is interpretation, which is prior to any formal checking. This
is the step Wittgenstein's critique of \textit{Principia} was about.

\subsection{Autoformalization}
\label{sec:autoformal}

Language models now produce the translation $\tau$ in \eqref{eq:pipeline}.
The kernel then checks a proof of whatever the model wrote. This places the
least checked step of the pipeline in the hands of its least surveyable
participant, and so makes Wittgenstein's worry more pressing, not less. The
evidence bears this out. \citet{Ospanov2025} found that a pipeline required
both to formalize and to prove competition problems performs far below the
separately reported accuracies of each step, and traced much of the shortfall
to discrepancies between formal and informal statements.

\subsection{Sameness of theorem as a grammatical matter}

The conclusion I draw is that ``the formal theorem is the informal one'' is
not a fact that formalization discovers. It is a criterion that the community
adopts after reading and comparing, and that it can revise when a mismatch
comes to light. In Wittgenstein's terms, the identity of formal and informal
theorem is a matter of grammar.

This does not diminish formalization. \citet{Avigad2024} surveys the growing
role of formal methods in mathematics, and I agree that formal libraries are a
real gain in rigour: once the statement is accepted, the kernel's certificate
is far more reliable than any human referee's. The claim is only that they do
not remove the need for human judgement. They concentrate it at the point
where Wittgenstein located it.

\section{Objections and replies}
\label{sec:objections}

\paragraph{``Success refutes him.''}
Formal verification works, and mathematics is being formalized at scale, so
Wittgenstein's doubts about formal foundations were simply mistaken. Reply:
the success should be granted in full. The question is what it consists in.
The preceding sections show that it depends on surveyable statements, an
accepted kernel and human-judged translations. Wittgenstein doubted that
formal systems ground mathematics, not that they can be useful, and the
success of formalization is compatible with, and in fact illustrates, his
view of what grounds it.

\paragraph{``Surveyability is obsolete.''}
Mathematicians accepted the four-colour theorem decades ago, so the
surveyability requirement has been quietly dropped. Reply: it has not been
dropped but moved (\S\ref{sec:relocation}). The de Bruijn criterion, the
practice of independent rechecking and the use of blueprints show that the
community still demands surveyability, now of different objects.

\paragraph{``Kripke cuts both ways.''}
If rule-following scepticism applies to kernels, it applies equally to human
checkers, so the argument proves too much. Reply: agreed, and that is the
point. The machine creates no new sceptical problem. What it changes is where
the agreement that sustains the practice is located (\S\ref{sec:kernel}).

\paragraph{``Wrong Wittgenstein.''}
Mathlib is classical, so a finitist Wittgenstein has nothing to say about it.
Reply: the argument never relies on finitism (\S\ref{sec:finitism}). The four
claims it uses come from the later work and are independent of the finitism
question.

\paragraph{``Anachronism.''}
Wittgenstein never saw a computer proof, so applying his remarks to proof
assistants is anachronistic. Reply: he discussed Turing's machines and
calculating machines directly (\RPP{} I \S1096; \PI{} \S193), and
\citet{Floyd2023} documents how his remarks on surveyability developed in
conversation with Turing. The questions he asked about calculating machines
are the questions proof assistants now pose.

\paragraph{``The certificate--paradigm distinction is just understanding.''}
Talk of a missing paradigm role is a roundabout way of saying that nobody
understands the proof. Reply: understanding is usually construed as a mental
state. The paradigm role is a public feature of practice, visible in whether
a proof's method is reused, taught and cited. The two often coincide, but
they come apart in both directions. A proof can be understood by one person
who never shares it, and so play no paradigm role; and an AI-generated proof
can become a paradigm once someone extracts and reuses its method.

\section{Conclusion}
\label{sec:conclusion}

Proof assistants make Wittgenstein's questions about proof concrete rather
than settling them. Surveyability has moved from the proof term to the
statement, the definitions, the kernel and the blueprint, and formal practice
is organized to keep those objects surveyable. The kernel's verdict counts as
proof because a community uses it as a criterion, as its handling of
soundness bugs shows, and so machine-checked theorems are not known
empirically in any sense that distinguishes them from calculation by hand.
Whether a formal theorem is the theorem mathematicians meant is decided by
people comparing statements, which is the step Wittgenstein's critique of
\textit{Principia} was about, and which AI translation now makes more
pressing.

The positive proposal of the paper is the distinction between proof as
certificate and proof as paradigm. Formal verification, increasingly driven by
AI, delivers certificates at a scale no human community could match. That is
a genuine achievement. But proof in Wittgenstein's fuller sense, as a pattern
that reshapes how we apply our concepts, still requires someone to take the
proof in. A practical lesson follows: invest in readable statements, small
kernels and good blueprints, because that is where human understanding of
formal mathematics now resides.

\clearpage
\section*{Reflections}
\addcontentsline{toc}{section}{Reflections}
\label{sec:reflections}

\begin{wrapfigure}{r}{0.36\textwidth}
  \vspace{-12pt}
  \centering
  \includegraphics[width=0.34\textwidth]{grave-photo.jpg}
  \captionsetup{font=footnotesize, justification=raggedright, singlelinecheck=false}
  \caption*{The author at Wittgenstein's grave, Ascension Parish Burial
  Ground, Cambridge, January 2025. A visitor has left a small ladder on the
  stone.}
  \label{fig:grave}
  \vspace{-12pt}
\end{wrapfigure}

I first came upon the writings of Ludwig Wittgenstein, not in a college
philosophy course, but rather by chance while working in a bookstore in New
York City. During this time in the late 1980s, I was reading a ton of books
and papers on the philosophy of mathematics, mostly inspired by the work of
William Lawvere. His work on topos and category theory, itself inspired by the
mathematics of Alexander Grothendieck, and the logic of Hegel, pushed me
deeper and deeper in algebraic abstractions. None of their works mentioned
Wittgenstein, but I soon found my way into the labyrinth of his Cambridge
Lectures on the philosophy of mathematics, his \textit{Remarks on the
Foundations of Mathematics} and most importantly, the unpublished notes called
the \textit{Big Typescript}. I thank him for the many years I have spent
chasing his ideas, his manuscripts, and the notes of those who knew him.

\clearpage
\nocite{TLP,RFM,PI,PR,PG,LFM,RPP,Shanker1987}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}